\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=152mm,textheight=229mm,headheight=14pt,headsep=16pt,footskip=25pt,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{deep}{HTML}{123D55}
\definecolor{bluegreen}{HTML}{006B62}
\definecolor{ochre}{HTML}{A34915}
\definecolor{slate}{HTML}{536376}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=bluegreen,
pdftitle={Extremal genus witnesses in rooted graph arrangements},
pdfauthor={Hongtai Chen},pdfsubject={Topological graph theory, extremal combinatorics}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\HH}{\mathcal{H}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Trees}{\mathcal{T}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\tor}{\mathbb{T}^2}
\newcommand{\dd}{\delta}
\newcommand{\ee}{\varepsilon}

\newcommand{\gen}{\operatorname{gen}}

\allowdisplaybreaks[1]
\title[Extremal genus witnesses]{Extremal genus witnesses in rooted\\ graph arrangements}
\author{Hongtai Chen}
\date{}
\begin{document}

\begin{abstract}
Let a connected root and other connected subgraphs meeting it
cover a graph of orientable genus $h\ge1$ with its rotations fixed.
Suppose that reaching genus $h$ with the root requires $4h$ other
members, the largest possible minimum. We characterize the minimal
sets reaching $h$ by the complements of spanning trees in one-face
maps of genus $h$. Each edge in the complement contributes a pair
of labels chosen from a prescribed simple graph. We also give the
converse construction. The genus of every rooted subfamily can be
recovered from just the planarity tests on the root and four other
members, by counting partitions into nonplanar quartets modulo two.
If the maximum number of disjoint minimal sets is $k$, the largest
possible number of nonroot deletions needed to lower the genus is
of order $k\log(h+1)$, uniformly in both parameters. For $h=1$ we
obtain the exact bound $2\lfloor(4k+2)/3\rfloor$ and a sharp bound on
the number of minimal sets. Both are attained by simple arcs on a flat
torus, each bending at most once, with every pair crossing exactly once.
\end{abstract}
\maketitle

\section{Introduction}

Can planarity tests determine genus? Fix the rotations of a graph
covered by connected subgraphs, one of which meets all the others.
Call this member the root. For each choice of exactly four other
members, we are told whether their union with the root is planar. We show that
these answers determine the genus of \emph{every} subfamily containing
the root if attaining the full genus $h\ge1$ requires $4h$ nonroot
members. The key is to count partitions into nonplanar quartets modulo
two. If the minimum drops to $4h-1$, the same data can leave the genus
of a triple undetermined. In the extremal case we also characterize all
minimal subfamilies attaining $h$ with the root and give sharp bounds
on the cost of lowering the genus.

\subsection{Arrangements and witnesses}
A rotation system prescribes the cyclic order of the half-edges at each
vertex of a finite graph. All subgraphs inherit their rotations by
deletion. Write $\gen(K)$ for the minimum genus of a closed connected
orientable surface admitting an embedding of $K$ respecting these
rotations. In particular, planarity always refers to the given rotations.

A \emph{rooted arrangement} is a cover of $G$ by nonempty connected
subgraphs $G_0,G_1,\ldots,G_n$ such that the root $G_0$ has a common
vertex with each $G_i$. Members may share edges. For $J\subseteq[n]
=\{1,\ldots,n\}$ write
\[
       G[J]=G_0\cup\bigcup_{i\in J}G_i .
\]
Suppose $\gen(G)=h\ge1$. A \emph{witness} is an inclusion-minimal
$J$ such that $\gen(G[J])=h$. We denote the family of witnesses by
$\HH$, always omitting the root. The packing number $\nu$ is the
largest number of pairwise disjoint witnesses. The transversal number
$\tau$ is the minimum number of nonroot labels meeting every witness,
equivalently the minimum number of nonroot members whose deletion lowers
the genus. Counts and intersections refer to sets of labels.

Colin de Verdi\`ere, Medina, Rold\'an-Pensado and Salazar
\cite[Theorem~1]{CMRS} proved that some witness has
size at most $4h$, and that this bound is sharp. Their bound of $4g+5$
members for detecting genus greater than $g$ counts the root. Taking
$g=h-1$ leaves $4h$ nonroot members. For $g=0$ the same theorem detects
nonplanarity using the root and at most four other members.

The problem grew out of work on pseudocircles by Ortner~\cite{Ortner}.
For pairwise intersecting graphs, a preprint by Jandhyala
\cite[Theorem~1.1]{Jandhyala} gives a sharp bound of $4h$ members
\emph{in total} when no root is prescribed.
We study the equality case of the rooted bound. Our main results assume
\begin{equation}\label{eq:condition}
  \gen(G)=h,\qquad \gen(G[J])<h\quad\text{whenever } |J|<4h .
\end{equation}
This condition specifies the size of a \emph{smallest} witness.
It leaves open which sets are inclusion-minimal witnesses, whether
they all have the same size, and how much genus survives on the
other subfamilies.

\subsection{The representation}
For a multigraph $D$, loops and parallel edges are permitted.
For $A\subseteq E(D)$ let $c(A)$ count the components of $(V(D),A)$,
including isolated vertices. Write
\[
 \beta(A)=|A|-|V(D)|+c(A),\qquad \beta(D)=\beta(E(D))
\]
for the cycle ranks. A cycle may be a loop or consist of two parallel
edges. Let $\Trees(D)$ denote the set of spanning trees of $D$.

\begin{theorem}[Representation and converse]\label{th:structure}
Under \eqref{eq:condition} there is a connected multigraph $D$ with
$\beta(D)=2h$, admitting a cellular embedding with one face in a closed
orientable surface, such that deleting any one or two edges leaves $D$
connected. For each $e\in E(D)$ there is a nonempty simple graph $B_e$
without isolated vertices. Their vertex sets are pairwise disjoint
subsets of $[n]$. The witnesses are exactly the sets
\begin{equation}\label{eq:product}
    \bigcup_{e\notin T} a_e ,
 \qquad T\in\Trees(D),\qquad a_e\in E(B_e),
\end{equation}
where each $a_e$ is a two-element set of labels. For fixed $D$ and
$(B_e)$, each witness determines $T$ and all the chosen pairs uniquely.

Conversely, every such $D$ and collection $(B_e)$, with any number of
unused labels, admit a realization satisfying \eqref{eq:condition} and
\eqref{eq:product}. All members can be simple arcs through a common point.
\end{theorem}

In particular, every witness has size $4h$. The complements of spanning
trees are the bases of the cographic matroid of $D$. To obtain a single
such matroid, we first show that pairs of labels contributing independent
homology classes must be disjoint. Otherwise we could extend those
classes to a basis using fewer than $4h$ labels. The main topological
step is to represent all the resulting directions \emph{simultaneously}
by loops of a single one-vertex map. Its dual gives $D$
(Section~\ref{sec:homology}). Section~\ref{sec:realize} proves the
converse and shows that the number of graphs $B_e$ can be any integer
from $2h$ to $6h-3$, and no other value.

\subsection{Local data determine all genera}
Call $Q\subseteq[n]$ a nonplanar quartet if $|Q|=4$ and
$G[Q]$ is nonplanar. Let $\mathcal P$ be the set of these quartets.
For $X\subseteq[n]$ let $N(X)$ be the number of unordered partitions
of $X$ into members of $\mathcal P$, with $N(\varnothing)=1$.

\begin{theorem}[Four-label reconstruction]\label{th:parity}
Under \eqref{eq:condition}, for every $J\subseteq[n]$ one has
\begin{equation}\label{eq:recover}
       \gen(G[J])=\max\{ |X|/4:X\subseteq J,\ N(X)\text{ is odd}\}.
\end{equation}
In particular, the witnesses are exactly the $4h$-element sets $X$
for which $N(X)$ is odd.
\end{theorem}

Given $J$, formula \eqref{eq:recover} uses only the nonplanar
quartets contained in $J$. We need neither the graphs in
Theorem~\ref{th:structure} nor the value of $h$. Why count partitions modulo two? On eight labels,
two disjoint nonplanar quartets can occur in genus one as well as in
genus two. In the examples of Section~\ref{sec:parity}, the eight labels
admit $18$ such partitions in genus one and $3$ in genus two.

In the representation each nonplanar quartet splits uniquely into two
active pairs. Grouping partitions by the resulting pairing of $X$ gives
one determinant per group, computed from the binary loop intersection
matrix~\cite{Moran}. As the sets $V(B_e)$ are disjoint, at most one
determinant contributes to the parity (Section~\ref{sec:parity}).

The threshold is sharp. For all $h\ge1$ and $n\ge4h$, two arrangements
of genus $h$ with minimum witness size $4h-1$ can agree in genus on
every set except a single triple (Proposition~\ref{prop:missing}).
For $h\ge2$ and minimum size $4h-2$, even all genera on at most five
labels can fail to determine those on six (Section~\ref{sec:miss}).

\subsection{Extremal consequences}
For $h,k\ge1$ let $F(h,k)$ be the largest $\tau$ among arrangements
satisfying \eqref{eq:condition} and $\nu=k$, allowing $n$ to vary.

\begin{theorem}[Packing and deletion]\label{th:log}
There are absolute constants $c,C>0$ such that for all $h,k\ge1$,
\[
         c k\log(h+1)\le F(h,k)\le C k\log(h+1).
\]
In particular, even when every two witnesses intersect, the minimum
number of nonroot deletions needed to lower the genus is unbounded
as $h$ increases.
\end{theorem}

In Section~\ref{sec:general} we express $\tau$ as the length of a
shortest cycle in $D$ with suitable edge weights, and $\nu$ by a forest
decomposition criterion~\cite{NW}. This relates the ratio $\tau/\nu$
to girth bounds for sparse graphs~\cite{BS}. The lower bound uses
high-girth graphs with orientable one-face embeddings. We obtain examples
for every prescribed genus and packing number.

\begin{theorem}[Sharp bounds in genus one]\label{th:extrema}
For $h=1$ and $n\ge4$, condition \eqref{eq:condition} implies
\begin{align}
 |\HH| &\le \binom{\lfloor n/2\rfloor}{2}
              \binom{\lceil n/2\rceil}{2},\label{eq:count}\\
 \tau &\le \max\{\lfloor n/2\rfloor-1,\ \lfloor 2n/3\rfloor-2\},\label{eq:tau}\\
 \tau &\le 2\left\lfloor(4\nu+2)/3\right\rfloor.\label{eq:packing}
\end{align}
Each of \eqref{eq:count} and \eqref{eq:tau} is attained for every $n\ge4$,
and \eqref{eq:packing} is attained for every $\nu\ge1$.
All three statements of sharpness hold for simple polygonal arcs on the
flat torus, each with at most one bend, with every two arcs crossing
exactly once and no three meeting.
\end{theorem}

For example, ten members including the root can have $60$ witnesses in
genus one. Another arrangement of the same size has $27$ witnesses, any
two intersecting off the root, yet no three nonroot labels hit them all.
Section~\ref{sec:orders} examines pairwise intersections and when the
root can be omitted. Sections~\ref{sec:count} and~\ref{sec:construction}
prove the torus bounds and give explicit coordinates for the examples.
All proofs are independent of computational experiments.

\section{From label changes to a one-vertex map}\label{sec:homology}

\subsection{Surface homology}
Thicken the connected graph $G$ according to its rotations, using vertex
discs and untwisted edge bands. Capping the boundary circles by discs
gives a cellular embedding in a closed orientable surface $S$ of genus
$h$. Indeed, every embedding respecting the rotations contains the same
oriented regular neighbourhood, and capping minimizes the genus.
We work over $\Q$ and put $H=H_1(S;\Q)$, of dimension $r=2h$.
For a connected embedded subgraph $K$ let $W(K)$ be the image of
$H_1(K;\Q)$ in $H$.

\begin{lemma}\label{lem:surface}
The restriction of the algebraic intersection form to $W(K)$ has
rank $2\gen(K)$. In particular, $W(K)=H$ if and only if $\gen(K)=h$.
In this case the embedding of $K$ in $S$ is cellular.
\end{lemma}

\begin{proof}
Let $N$ be a closed regular neighbourhood of $K$. It retracts to $K$.
The intersection form on $H_1(N;\Q)$ has rank $2\gen(K)$, as is seen
from a handle basis together with boundary classes. The form is the
pullback of the one on $W(K)$, since intersections can be computed
inside $N$. Pullback by a surjection preserves rank. The full form
on $H$ is nondegenerate, giving the equivalence.

If the components of the closed complement of $N$ have genera $g_i$
and boundary counts $b_i$, Euler characteristic gives
$h=\gen(K)+\sum_i(g_i+b_i-1)$. Each summand is nonnegative, and equality
$h=\gen(K)$ forces every component to be a disc.
\end{proof}

\subsection{Short generators}
Write $W_J=W(G[J])$. We recall the rooted walk decomposition behind
the short cycle argument of \cite[Lemma~2.1 and Section~3]{Jandhyala}.

Fix a vertex $o$ of the root. For each nonroot label $i$ choose an
attachment $v_i\in G_0\cap G_i$ and a walk in $G_0$ from $o$ to $v_i$.
For each vertex $x$ of $G_i$, let $P_i(x)$ be this walk followed by
a walk from $v_i$ to $x$ in $G_i$. Choose $P_0(x)$ in $G_0$.
For $x\in G_i\cap G_j$ put
\[
              c_{ij}(x)=[P_i(x)-P_j(x)]\in H .
\]
We subtract oriented chains having the same endpoints.

\begin{lemma}\label{lem:generators}
Under \eqref{eq:condition}, $W_\varnothing=W_{\{i\}}=0$ for all
$i\in[n]$. The classes $c_{ij}(x)$ are independent of the choices of
walks and attachments. For each $J\subseteq[n]$,
\begin{equation}\label{eq:sum}
 W_J=\sum_{\{i,j\}\subseteq J} W_{\{i,j\}},\qquad
 W_{\{i,j\}}=\Span\{c_{ij}(x):x\in G_i\cap G_j\}.
\end{equation}
Each nonzero summand is a line. Two nonzero summands sharing a label
are the same line.
\end{lemma}

\begin{proof}
In a closed walk in $G[J]$ assign each edge occurrence to a label
$i\in J\cup\{0\}$ containing it. For an occurrence $xy$ with label $i$,
use the cycle $P_i(x)+xy-P_i(y)$. Its class belongs to $W_{\{i\}}$
if $i\ne0$ and to $W_\varnothing$ otherwise. At each change from label
$i$ to label $j$ at $y$, add $P_i(y)-P_j(y)$. The inserted terms cancel
around the walk. Thus all $W_J$ are generated by root and singleton
contributions and changes of label. This decomposition holds even
without \eqref{eq:condition}.

For $J=[n]$ these generators span $H$ by Lemma~\ref{lem:surface}.
Each uses at most two nonroot labels. Any nonzero vector from a root or
singleton space could be extended to a basis by $r-1$ such generators.
This would give full genus on at most $1+2(r-1)<4h$ nonroot labels,
a contradiction. Thus the root and singleton spaces vanish. All choices
of a path to $x$ via the root and one member consequently agree modulo
cycles of class zero. Changes involving the root vanish as well.
Applying the decomposition first to pairs and then to $J$ proves
\eqref{eq:sum}.

Two independent vectors from one summand or from two summands sharing
a label could likewise be extended to a basis on at most
$3+2(r-2)<4h$ nonroot labels. This proves both final assertions.
\end{proof}

Call a pair $ij$ of distinct nonroot labels \emph{active} if
$W_{\{i,j\}}\ne0$. Call its line a \emph{direction}. For each
direction $e$ let $B_e$ consist of the active pairs of that direction
and their endpoints. Lemma~\ref{lem:generators} gives disjoint vertex
sets. A set of labels reaches full genus precisely when its active
pairs span $H$. Thus a witness consists of one pair for each direction
in a basis. Conversely every such selection is minimal, since deleting
any of its labels loses a basis direction and creates no new active
pair. The selected directions and the pairs are recovered uniquely
from the labels.

\subsection{Simultaneous representatives}
It remains to show that the direction bases are the complements of
spanning trees of a single multigraph. Representing each direction by a
separate cycle would not by itself give this conclusion.

\begin{lemma}\label{lem:bouquet}
The surface $S$ admits a cellularly embedded one-vertex graph $L$ with
one loop for each direction, representing a nonzero class on that line.
\end{lemma}

\begin{proof}
For each direction $e$ choose one active pair $ij$ in $B_e$.
Choose a vertex $x_e\in G_i\cap G_j$ with $c_{ij}(x_e)\ne0$ and paths
$Q_i,Q_j$ from the root to $x_e$ in $G_i,G_j$, respectively, minimizing
their total number of edges over all such choices for this pair.
By Lemma~\ref{lem:generators}, after prefixing walks inside the root,
these paths give the indicated nonzero class.

Neither path returns to the root after its starting vertex, since it
could be shortened. Also $x_e$ is off the root, as a change of labels
on the root has class zero. At every common vertex $y\ne x_e$ of the
two paths we have $c_{ij}(y)=0$, by truncation and minimality. Paths
chosen for different directions have zero change of label wherever
they meet. Indeed, an active pair across the groups would have to have
both directions. In particular $x_e$ belongs to no path chosen for a
different direction, since at any such meeting with a label $k$ we would
have $c_{ij}(x_e)=c_{ik}(x_e)+c_{kj}(x_e)=0$.

For each $e$ remove the last edge $d_e$ of $Q_i$ from the union of
the root and the selected paths. This edge is not on $Q_j$, since then
its preceding vertex would give the same nonzero change of label.
It lies on no path from another direction either. The remaining graph
$U$ is connected, because the truncated paths still start on the root
and $Q_j$ still reaches $x_e$.

We claim $W(U)=0$. For each vertex $y$ of $U$ take a walk $R_y$ from
$o$ along the root and then along a remaining path prefix to $y$, using
the root alone where possible. All such choices differ by a cycle of
class zero, by the meeting properties just proved. At $x_e$ only $Q_j$
remains. For every oriented edge $yz$ of $U$ one therefore has
$[R_y+yz-R_z]=0$, as can be checked on a prefix containing that edge
or inside the root. Summing around any closed walk proves the claim.

Take a spanning tree of $U$ and add back the edges $d_e$. The fundamental
cycle of $d_e$ has class $\pm c_{ij}(x_e)$, since replacing tree paths
by the chosen prefixes costs only cycles in $U$. These cycles span $H$,
so the new graph is cellular by Lemma~\ref{lem:surface}. Shrinking its
tree inside a disc neighbourhood gives the required one-vertex map.
\end{proof}

\begin{proof}[Forward implication of Theorem~\ref{th:structure}]
Let $D$ be the cellular dual of $L$. It is connected with one face.
Euler's formula gives $\beta(D)=2h$. Identify primal and dual edges.
The map from $\Q^{E(D)}$ sending each coordinate vector to the
corresponding oriented loop class has kernel the space of cellular face
boundaries of $L$. Up to choices of edge signs, this is the cut space
of $D$, the row space of its vertex-edge incidence matrix. This is the
one-vertex case of the tree--cotree description of homology
\cite{Erickson}.

Indeed, weighting the faces of $L$ and summing their oriented boundaries
gives on each edge the difference of the two incident weights. A set
$A$ of columns is dependent exactly when a nonzero difference vector
is supported in $A$. Such weights are constant on every component of
$D-A$ and nonconstant overall, so they exist precisely when $D-A$ is
disconnected. A basis
therefore has complement a spanning tree. The columns are nonzero and
no two are proportional, which rules out cuts of size one or two.
The description after Lemma~\ref{lem:generators} now gives
\eqref{eq:product}.
\end{proof}

\section{Realization and the number of directions}\label{sec:realize}

\begin{proof}[Converse in Theorem~\ref{th:structure}]
Start with the given orientable one-face embedding of $D$. By Euler's
formula its genus is $h$. Its dual $L$ has a single vertex $o$. Use a
disc at $o$ and one rectangular band for each loop of $L$. By the
face-boundary argument above, the loop classes $u_e$ span $H$,
are nonzero and pairwise nonproportional, and have precisely the desired
bases.

Orient the edges of each $B_e$ arbitrarily. In the corresponding band,
identified with $[0,1]^2$ and attached to the disc along its left and
right sides, give each label $i$ of $B_e$ its own horizontal row at height
$y_i$ in $(1/4,3/4)$. Its left branch runs along this row from $x=0$
to $x=1/2$. The right branch starts at $(1,1/8)$, goes to $(3/4,1/8)$
and runs upwards to height $7/8$. Modify the right branch of $j$ in
thin, pairwise disjoint horizontal strips centred on the rows as follows.
For each $i\to j$, replace the vertical segment across the strip at
$y_i$ by a rectangular detour to $x=1/3$ and back, with the two
horizontal pieces on the strip boundaries. This crosses the left
branch of $i$ once. Make no detour on the other rows.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\draw[slate,fill=bluegreen!3] (0,0) rectangle (7.2,3.55);
\draw[slate,line width=1.15pt] (0,0)--(0,3.55) (7.2,0)--(7.2,3.55);
\foreach \y/\i in {.91/1,1.75/2,2.59/3}{
 \draw[very thick,deep] (0,\y)--(3.6,\y);
 \fill[deep] (3.6,\y) circle(1.3pt);
 \node[left] at (0,\y) {$L_{\i}$};
}
\draw[very thick,ochre,densely dashed] (7.2,.38)--(5.4,.38)--(5.4,.66)
 --(2.4,.66)--(2.4,1.16)--(5.4,1.16)--(5.4,2.34)
 --(2.4,2.34)--(2.4,2.84)--(5.4,2.84)--(5.4,3.23);
\fill[ochre] (5.4,3.23) circle(1.4pt);
\node[right] at (7.2,.38) {$R_2$};
\foreach \y in {.91,2.59} {\fill[deep] (2.4,\y) circle(2pt);}
\end{tikzpicture}
\caption{One band. The dashed right branch of label $2$ crosses the left
branches of labels $1$ and $3$, encoding $1\to2$ and $3\to2$.
Other right branches are omitted. The two vertical sides attach to the
vertex disc.}
\label{fig:band}
\end{figure}

Join the starting points of the branches to $o$ by radial segments
in the disc. The two branches of a label together with their radial
segments form a simple arc through $o$, since there is no detour on its
own row. Right branches may share parts of their routes, including
a common radial segment for each band. See Figure~\ref{fig:band}. Subdivide the
union at all crossings, endpoints, bends and ends of shared segments,
and take the induced rotations. Use a short arc through $o$ inside the
disc as the root, disjoint from the other arcs except at $o$. Unused
labels can be placed in the same way.

We compute all changes of label from $o$. Two right branches meeting
in the same band give class zero, since they enter from the same end.
The same holds at $o$. A meeting of a left and a right branch gives
$\pm u_e$, since the resulting cycle traverses the band once. Such
meetings occur precisely for the edges of $B_e$. The root and any one
other arc form a tree, so the walk decomposition in the first paragraph of
the proof of Lemma~\ref{lem:generators} applies with zero singleton
spaces. It follows that the homology image for $J$ is the span of
those $u_e$ for which $B_e[J\cap V(B_e)]$ contains an edge.

The full image is $H$. As the supports are disjoint, obtaining rank
$r$ requires at least $2r$ labels. Lemma~\ref{lem:surface} gives
\eqref{eq:condition}, and minimality yields precisely \eqref{eq:product}.
\end{proof}

\begin{corollary}\label{cor:q}
The possible numbers $q$ of directions are exactly the integers
$2h\le q\le6h-3$.
\end{corollary}

\begin{proof}
Put $r=2h$. Clearly $q\ge r$. If $D$ has one vertex, $q=r$.
Otherwise every vertex has degree at least three by the cut condition.
Hence $2q\ge3|V(D)|$, which with $\beta(D)=r$ gives $q\le3r-3$.

Take a polygon with $2r$ sides and identify opposite sides in reversed
boundary order. All vertices become one, since $\gcd(2r,r-1)=1$ for
even $r$. The result has genus $h$. The first $r$ sides give a homology
basis $u_1,\ldots,u_r$, since the only face has zero cellular boundary.
Draw the fan of $2r-3$ diagonals from the initial vertex of the first
side. In order, their classes are the prefix sums of the basis of lengths
$2,\ldots,r$ and the suffix sums of lengths $r-1,\ldots,2$, the latter
list empty if $r=2$. This follows by tracing the polygon boundary to the
other endpoint. All these columns and the original basis columns are
nonzero and pairwise nonproportional. Keeping any subset of the diagonals
gives a one-vertex cellular map whose dual meets the cut condition by
the face-boundary argument. Apply the converse of
Theorem~\ref{th:structure}, for instance with every $B_e=K_2$.
\end{proof}

\section{Recovering the genus from four-label tests}\label{sec:parity}

We can retain more information than the family of minimal sets reaching
$h$. For a given representation write
\[
       A(J)=\{e\in E(D):\text{some edge of }B_e\text{ is contained in }J\}.
\]
Let $L[A]$ denote the one-vertex graph retaining just the loops in $A$.
For the map of Lemma~\ref{lem:bouquet}, the full arrangement and $L$
are embedded in the same surface. Equation~\eqref{eq:sum} and the choice
of representatives give $W(G[J])=W(L[A(J)])$. This equality also
holds in the converse construction. Lemma~\ref{lem:surface} yields
\begin{equation}\label{eq:allgenera}
         \gen(G[J])=\gen(L[A(J)]) .
\end{equation}

Draw a chord between the two ends of each loop on the vertex disc.
Let $M$ be the zero-diagonal symmetric matrix over $\mathbb F_2$
with $M_{ef}=1$ exactly when the ends of $e$ and $f$ alternate.
For any set of loops $A$ the chord diagram genus formula
\cite{Moran} gives
\begin{equation}\label{eq:moran}
       2\gen(L[A])=\rk_{\mathbb F_2} M[A,A] .
\end{equation}
Indeed the loops freely generate the first homology of the regular
neighbourhood over $\mathbb F_2$. Their intersections can be computed
inside the vertex disc, giving the matrix in \eqref{eq:moran}. As in
Lemma~\ref{lem:surface}, the form on the neighbourhood has rank twice
its genus. This argument uses a basis of the neighbourhood itself, so
no change of coefficients in a chosen rational subspace is needed.

\begin{proof}[Proof of Theorem~\ref{th:parity}]
By \eqref{eq:allgenera} and \eqref{eq:moran}, each member of $\mathcal P$
is the union of two active pairs with alternating directions. These
pairs are unique, since the supports are disjoint and each direction
requires two labels.

Fix $X\subseteq J$ of size divisible by four. A partition counted by
$N(X)$ therefore refines uniquely to a partition $\pi$ of $X$ into
active pairs. For a fixed $\pi$ let $M_\pi$ have rows and columns
indexed by its pairs, with the entry for two pairs of directions $e,f$
equal to $M_{ef}$. The number of partitions that give $\pi$ is the
number of perfect matchings of the graph with adjacency matrix $M_\pi$.
Its parity is $\det M_\pi$ in $\mathbb F_2$. In the determinant
expansion each non-involution cancels with its inverse by symmetry.
Fixed points contribute zero, leaving exactly the perfect matchings.

If some direction occurs twice in $\pi$, two rows coincide, giving zero.
There is at most one $\pi$ with all directions distinct. Indeed, in that
case $X$ uses exactly two labels of every represented direction, forcing
each pair. Thus odd $N(X)$ requires a nonsingular principal submatrix of
$M[A(J),A(J)]$ of order $|X|/2$. Conversely, from any nonsingular
principal submatrix choose one active pair inside $J$ for each of its
indices. Their union $X$ gives one nonzero determinant contribution,
with all other contributions zero. In particular $N(X)$ is odd.

An alternating matrix has a nonsingular principal submatrix of order
its rank. For a nonzero matrix, pivot on a nonzero off-diagonal entry
and its transpose. The corresponding principal block of order two is
nonsingular. Its Schur complement is alternating with rank smaller by
two. By induction the desired index set is obtained by adjoining the
two pivot indices to one for the Schur complement, by the block
determinant identity. The zero matrix uses the empty set.
Combining this fact with \eqref{eq:allgenera} and \eqref{eq:moran}
proves the reconstruction formula.
\end{proof}

For example, four pairwise alternating chords with one active pair per
chord give eight labels. The full label set has three partitions into
nonplanar quartets and the genus is two. In contrast, two alternating
chords with direction graphs $K_4,K_4$ give eight labels with
$\binom42^2/2=18$ partitions and genus one. Thus merely finding two
disjoint nonplanar quartets does not certify a second handle.

\subsection{What the quartet tests can miss}\label{sec:miss}
If a witness has fewer than $4h$ labels, \eqref{eq:recover} fails
on it simply by size. The following obstruction applies to \emph{any}
rule based on quartet tests. It also distinguishes testing exactly four
labels from testing at most four.

\begin{proposition}\label{prop:missing}
Let $h,n,p,q$ be integers with $h\ge1$, $n\ge4h$, $p,q\ge2$
and $p+q=n-4(h-1)$.
There is a rooted arrangement $\G$ and, for each of $p\binom q2$
distinct triples $T$, another rooted arrangement $\G_T$, all with
the same graph, rotations, root and $n$ nonroot labels. All have
genus $h$ and minimum witness size $4h-1$. Writing $\gamma_{\G}(J)$
for the genus on $J$ with the root, we have
\[
    \gamma_{\G}(J)-\gamma_{\G_T}(J)=
        \begin{cases}1&\text{if }J=T,\\0&\text{otherwise.}\end{cases}
\]
\end{proposition}

\begin{proof}
Start with loops at a common vertex and take a pendant edge there as
the root. Split each loop into two paths from that vertex to a private
vertex. Give each path a label, allowing the same label on both paths.
Each nonroot member is the union of all paths carrying its label, hence
is connected. Only completed loops contribute to the genus, since
an incomplete loop gives at most a pendant path. We use \eqref{eq:moran}
on the completed loops.

Partition the labels into sets $A,B$ of sizes $p,q$ and $h-1$ further
sets of size four. For each $a\in A$ take $n-3$ loops labelled $(a,a)$.
For each pair $\{b,c\}\subseteq B$ take one loop labelled $(b,c)$.
List these two families as $X$ and $Y$ in arbitrary orders. Place their
ends in the order $X,Y,X^{\rm rev},Y^{\rm rev}$, where the superscript
reverses a list. The alternating pairs form a complete bipartite graph.
The binary rank is two when both sides have a completed loop and zero
otherwise. Thus this block contributes one exactly when $J$ meets $A$
and contains at least two labels of $B$.

For each remaining set of four labels append a block of two loops
with alternating ends, assigning its four labels bijectively to the
four paths. Different blocks do not alternate, so the genera add.
Each new block contributes one precisely when all four labels are
present. This gives $\G$, with minimum witness size $3+4(h-1)$.

Fix $T=\{a,b,c\}$ with $a\in A$ and $b,c\in B$. Replace the labels
on the $n-3$ loops of $a$ by $(a,z)$, one for each $z\in[n]\setminus T$.
The first block loses a handle on $T$. Whenever $a\in J$ and
$J\not\subseteq T$, at least one replacement loop is complete. If
$J$ is a proper subset of $T$, the first block already contributed
zero. No replacement affects a set omitting $a$ or the contribution
of any other block. Since $A$ contains another label, a witness of size $4h-1$
still exists. This proves the claim.
\end{proof}

Suppose only the answers to genus queries are available, and all
answers except those on triples are supplied for free. On $\G$ a
deterministic algorithm recovering all genera must query every one of
these $p\binom q2$ triples, even adaptively. An unqueried $T$ leaves
$\G_T$ indistinguishable. For fixed $h$, choosing $p$ near
$(n-4(h-1))/3$ gives a lower bound of order $n^3$. Querying all
triples gives the matching upper bound.

\par\penalty-250\smallskip
\noindent\textbf{Including smaller tests.}
Consider minimum witness size $4h-2$.
For $h=2$ use five loops with cyclic word $abcacbdede$.
Write $ij$ for the pair $\{i,j\}$ and assign the labels as follows.
\[
\begin{array}{c|ccccc}
 & a&b&c&d&e\\ \hline
 \mathrm{I}  &12&34&56&13&57\\
 \mathrm{II} &13&24&57&12&56
\end{array}
\]
The alternating pairs are $ab,ac,de$. Hence by
\eqref{eq:moran} the genus is the sum of two indicators, one for
completing $a$ and at least one of $b,c$, the other for completing
both $d$ and $e$. Write $[S]$ for the indicator that $J$ contains $S$,
abbreviating sets by their digits. The two genus functions are
\[
\begin{aligned}
 \gamma_{\mathrm I}(J)&=\max\{[1234],[1256]\}+[1357],\\
 \gamma_{\mathrm{II}}(J)&=\max\{[1234],[1357]\}+[1256].
\end{aligned}
\]
Each pair of the three quartets has union of size six. Thus on at
most five labels both functions are one if any of these quartets is
present and zero otherwise. Both have full genus two and minimum
witness size six. On $123456$ the two genera are one and two,
respectively. In fact the functions disagree only on $123456$ and
$123457$. Each label occurs on at most two paths, meeting only
at the root vertex if there are two. Thus every member is a simple arc.

For any $h>2$, append $h-2$ disjoint blocks of the form $xyxy$ to
each cyclic word, using two new loops and four fresh labels per block.
The intersection matrix is block diagonal, so the genera add. Each
block requires all four labels to contribute one to the genus.
The minimum witness size becomes $4h-2$, and the two arrangements
still agree on all genera with at most five labels and disagree on
$123456$.

\section{Counting, packing and deletion in arbitrary genus}\label{sec:general}

Write $w_e,b_e,p_e$ for the number of edges, the minimum vertex cover
size and the maximum matching size of $B_e$, respectively. In particular
$p_e\le b_e\le2p_e$, since the endpoints of a maximum matching cover
every edge.

\begin{proposition}\label{prop:formulas}
With the representation of Theorem~\ref{th:structure} one has
\begin{align}
 |\HH|&=\sum_{T\in\Trees(D)}\prod_{e\notin T}w_e,\label{eq:enumerate}\\
 \tau&=\min_{C\text{ a cycle of }D}\sum_{e\in C}b_e,\label{eq:girth}\\
 \nu&=\min_{A\subseteq E(D),\ \beta(A)>0}
       \left\lfloor\frac{\sum_{e\in A}p_e}{\beta(A)}\right\rfloor.
       \label{eq:forest}
\end{align}
\end{proposition}

\begin{proof}
Uniqueness in \eqref{eq:product} gives \eqref{eq:enumerate}.
Call an edge $e$ of $D$ disabled if the deleted labels cover all edges
of $B_e$. A witness survives exactly when the disabled edges can all
belong to a spanning tree, that is, when they form a forest. Since
the costs of disabling different edges add, \eqref{eq:girth} follows.

For $k\ge1$, a packing of $k$ witnesses uses at most $p_e$ pairs in
each $B_e$. Conversely, given $k$ spanning trees, with repetitions
allowed, whose complements use each $e$ at most $p_e$ times, take the
necessary disjoint pairs from a maximum matching of $B_e$. This gives
the required packing. We therefore need $k$ trees containing each $e$
at least $d_e=\max(0,k-p_e)$ times in total.

Make $d_e$ copies of each edge. The copies must be partitionable into
$k$ forests, since occurrences in the trees may be chosen to cover
the demands. This is sufficient too, since each forest extends to a
spanning tree in $D$. Parallel copies cannot occur in one forest.
By the forest decomposition theorem of Nash-Williams~\cite{NW} the
condition is precisely
\[
       \sum_{e\in A}d_e\le k(|A|-\beta(A))
       \quad\text{for all }A\subseteq E(D).
\]
Here the rank depends only on the support of a set of copies, so it
suffices to test all copies of each selected edge. A positive demand on a loop fails its singleton test, and loops of
zero demand may be ignored. Since $d_e\ge k-p_e$, the displayed
condition implies $k\beta(A)\le\sum_{e\in A}p_e$. Conversely apply
this last inequality to $A'=\{e\in A:p_e<k\}$ and use monotonicity
of the graphic rank $|A|-\beta(A)$. This proves \eqref{eq:forest}.
\end{proof}

\begin{remark}
For a small example in genus three, take $D=K_5$ and $B_e=K_3$ on
each of its ten edges, giving $30$ nonroot labels. The cycle rank is six. The graph $K_5$ admits
an orientable one-face embedding by \cite[Corollary~3.3]{Archdeacon}.
There are $5^3$ spanning trees by Cayley's formula, so $|\HH|=5^3\,3^6
=91\,125$. Each witness uses six of ten directions, and two pairs in
the same triangle must intersect. Thus $\nu=1$, while $\tau=6$ by
\eqref{eq:girth}.
\end{remark}

\subsection{A short weighted cycle}
We give a coarse self-contained version of the graph systolic bound.
For sharper girth estimates see Bollob\'as and Szemer\'edi~\cite{BS}.
The use of stationary non-returning walks is standard in Moore bounds
\cite{AHL}.

\begin{lemma}\label{lem:short}
Let a connected multigraph have cycle rank $b\ge1$ and positive edge
lengths of sum $L$. It has a cycle of length at most
\[
       4\bigl(2+\lceil\log_2(2b)\rceil\bigr)L/b .
\]
\end{lemma}

\begin{proof}
The case $b=1$ is immediate. Otherwise delete leaves and suppress
degree-two vertices, adding lengths along each suppressed path.
This preserves cycle rank, does not increase total length, and allows
each cycle of the resulting multigraph to be lifted with its length
unchanged. The remaining graph has minimum degree at least three,
$v\le2b-2$ vertices and $m=v+b-1\ge b$ edges.

Set $t=2+\lceil\log_2(2b)\rceil$. Choose the first directed edge
uniformly from the $2m$ choices. At each further step choose uniformly
among all edges directed out of the current vertex other than the reverse
of the previous directed edge. A loop has two directions. The uniform
distribution is stationary, since at a vertex of degree $d$ each outgoing
choice has $d-1$ possible predecessors, each giving it probability
$1/(d-1)$. The expected length of the walk of $t$ edges is at most
$tL/m$. At least half the probability is on walks of length at most
$2tL/m$. Each individual walk has probability at most $1/(2m\,2^{t-1})$.

There are therefore at least $m2^{t-1}>v^2$ such short walks. A repeated
vertex on one walk gives a cycle, since immediate reversals were
excluded. Otherwise two distinct simple paths have the same ordered
endpoints. Their union contains a cycle of length at most $4tL/m$,
as required.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:log}]
By \eqref{eq:forest} there is an edge set $A$ with
$\sum_{e\in A}p_e<(\nu+1)\beta(A)$. Some connected component of
positive cycle rank $b$ satisfies the same strict inequality with
$b$ in place of $\beta(A)$, by additivity. Apply Lemma~\ref{lem:short}
to this component with lengths $p_e$. Since $b\le2h$ and $b_e\le2p_e$,
\eqref{eq:girth} gives
\begin{equation}\label{eq:upper}
       \tau\le8(\nu+1)\bigl(2+\lceil\log_2(4h)\rceil\bigr).
\end{equation}
\end{proof}

\subsection{High girth with prescribed genus and packing number}

\begin{lemma}\label{lem:core}
For each integer $g\ge3$ there is a finite simple $4$-edge-connected
graph $D_0$ of girth at least $g$, with $m_0$ edges and positive even
cycle rank $r_0$ satisfying
\[
      m_0\le4\cdot16^g,\qquad m_0/r_0\le4/3 .
\]
\end{lemma}

\begin{proof}
Use the standard random deletion argument. Let $N=16^g$ and include
each possible edge independently with probability $16/N$. The expected
number of edges is $8(N-1)$. The expected number of cycles of length
less than $g$ is at most
$\sum_{i=3}^{g-1}16^i/(2i)<N/15$.
Hence some outcome has more than $4(N-1)$ edges after deleting one edge
from each short cycle. Retain exactly $4(N-1)+1$ edges.

Whenever a graph on $v$ vertices with more than $4(v-1)$ edges has a
cut of size at most four, one side, on $v'$ vertices say, induces more
than $4(v'-1)$ edges. Indeed, if both sides
failed this strict inequality, adding the cut would give at most
$4(v-1)$ edges. Retain such a side and repeat. A single vertex cannot
satisfy the strict inequality. The process ends with a $5$-edge-connected
graph. If its cycle rank is odd, delete one edge. This leaves a
$4$-edge-connected graph on, say, $v_0$ vertices with $m_0\ge4(v_0-1)$.
Thus $r_0=m_0-v_0+1\ge3m_0/4$. No deletion creates short cycles.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:log}]
Fix $k\ge1$. For $h\ge8192$ put $g=\lfloor\log_{16}(h/2)\rfloor\ge3$.
Take $D_0$ from Lemma~\ref{lem:core}. It has an orientable one-face
embedding by \cite[Corollary~3.3]{Archdeacon}. Since $r_0\le2h$, attach
$2h-r_0$ loops at one vertex, in pairs. Each pair may be inserted with
alternating ends in one corner, adding one handle and preserving the
single face. Equivalently, take a vertex sum with a one-vertex,
two-loop map of the torus at each step, concatenating the rotations.
The resulting graph $D$ has cycle rank $2h$ and still satisfies the
cut condition.

Use $B_e=K_{2p_e+1}$, with $p_e=kg$ on the added loops. On the core
edges initially take $p_e=\lceil k/2\rceil$. Every witness uses $r_0$
core edges, since each spanning tree is a tree of the core. Consequently
\[
      \nu\le\left\lfloor\frac{m_0}{r_0}\lceil k/2\rceil\right\rfloor
      \le k .
\]
Increase the core capacities one at a time in unit steps until all are
$k$. At that point repeating a single tree gives at least $k$ witnesses
disjoint off the root. Increasing a single capacity by one raises the
packing number by at most one, by \eqref{eq:forest}. Thus some choice
gives exactly $\nu=k$. Throughout this process every core edge costs
$b_e=2p_e\ge k$ and each added loop costs $2kg$. Every cycle costs
at least $kg$. By Theorem~\ref{th:structure} and \eqref{eq:girth},
\[
                 F(h,k)\ge k\lfloor\log_{16}(h/2)\rfloor .
\]
For every $h\ge1$ the one-vertex graph with $2h$ loops in successive
alternating pairs, all $B_e=K_{2k+1}$, gives $\nu=k$ and $\tau=2k$.
Together with \eqref{eq:upper} these estimates prove the uniform claim.
\end{proof}

\section{Pairwise intersections and partial orders}\label{sec:orders}

The general realization in Section~\ref{sec:realize} allows a common
point and disconnected pairwise intersections. We record what happens
under additional intersection assumptions, still for arbitrary $h$.

\begin{proposition}\label{prop:offroot}
Suppose all nonroot members meet pairwise. For every nonempty $J$,
the union $K_J=\bigcup_{i\in J}G_i$ without the root and the graph
$G[J]$ have the same genus.
\end{proposition}

\begin{proof}
If at most one direction is active on $J$, the image $W_J$ has
dimension at most one. Its alternating form is zero, so both genera
vanish. Otherwise fix an active pair $ij$ in $J$ and take a label $k$
from an active pair in $J$ of another direction. Choose
$x\in G_i\cap G_j$ with $c_{ij}(x)\ne0$, and choose
$y\in G_j\cap G_k$, $z\in G_k\cap G_i$. The class
\[
         c_{ij}(x)+c_{jk}(y)+c_{ki}(z)=c_{ij}(x)
\]
is carried by $K_J$. Indeed the fixed initial paths inside the root
cancel in the sum, and $jk,ki$ are inactive. Doing this for every active
direction gives $W(K_J)=W_J$. Apply Lemma~\ref{lem:surface}.
\end{proof}

\begin{proposition}\label{prop:orders}
If every two nonroot members have connected nonempty intersection,
each direction graph is the comparability graph of a strict partial
order.
\end{proposition}

\begin{proof}
For $x,x'\in G_i\cap G_j$, join $x$ to $x'$ within that intersection.
Adding and subtracting this path expresses $c_{ij}(x)-c_{ij}(x')$
as a sum of classes in $W_{\{i\}}$ and $W_{\{j\}}$, both zero. Write
$h_{ij}$ for the common value. We use the integral lattice $H_1(S;\Z)\subset H$.
Every simple closed curve in $S$ has zero or primitive class. Indeed,
a nonseparating curve admits a transverse curve meeting it once, obtained
by cutting the surface and joining corresponding boundary points.
If $ij$ is active, $h_{ij}$ is primitive. The integral walk decomposition
in Lemma~\ref{lem:generators} expresses every class of the pair with the
root as an integer multiple of $h_{ij}$. At least one simple cycle has
nonzero class since simple cycles generate the cycle group.

For distinct $i,j,k$ the class $h_{ij}+h_{jk}+h_{ki}$ is zero or primitive.
To see this, choose one switching vertex in each of the three pairwise
intersections and connect successive switching vertices by paths in the
corresponding members. Every such closed walk in the prescribed cyclic
order has the indicated class, since changing a connecting path changes
it by a class in a single member. Take a walk of minimum total length.
If the three members share a vertex, length zero is possible. Otherwise
the switches are distinct. A repetition within one path permits
shortening. If two paths meet away from their designated switch, move
that switch to the other meeting vertex and omit the intervening parts.
This again shortens the walk. Thus a nonconstant minimum walk is simple,
which proves the assertion.

Choose a primitive generator $v$ for one direction and put $i\prec j$
when $h_{ij}=v$. This relation is asymmetric. If $i\prec j\prec k$,
the preceding class is $2v+h_{ki}$ with $h_{ki}\in\{0,v,-v\}$. Only
$h_{ki}=-v$ yields zero or a primitive vector. Thus $i\prec k$.
\end{proof}

\section{Sharp bounds on the torus}\label{sec:count}

For the rest of the paper we take $h=1$. By Corollary~\ref{cor:q},
there are $s=2$ or $3$ directions. Any two distinct directions form
a basis. Thus $G[J]$ is planar exactly when at most one direction graph
contains an edge with both ends in $J$. In particular each witness
consists of one edge from each of two different direction graphs.

Number the direction graphs $B_1,\ldots,B_s$. Write $n_i,e_i,b_i,p_i$
for their vertex counts, edge counts, minimum vertex cover sizes and
maximum matching sizes. Put $m=\sum_i n_i\le n$ and $P=\sum_i p_i$.
The formulas of Proposition~\ref{prop:formulas} specialize to
\begin{equation}\label{eq:formulas}
 |\HH|=\sum_{i<j}e_i e_j,\qquad
 \tau=\sum_i b_i-\max_i b_i,\qquad
 \nu=\min\{\lfloor P/2\rfloor,\ P-\max_i p_i\}.
\end{equation}
The first two follow by counting pairs and disabling all but one
direction. For the third, every witness needs two matching edges, at
least one outside a largest matching group. For attainability take
maximum matchings and use one colour per group. If a largest colour has
at least half the edges, match all others to it. Otherwise discard one
edge of a largest colour when $P$ is odd. There are now $2d$ edges and
each colour has size at most $d$. List them in consecutive colour blocks
and pair position $j$ with $j+d$ for $1\le j\le d$. No pair is
monochromatic, and all selected edges are vertex-disjoint.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 lab/.style={circle,fill=white,inner sep=0pt,minimum width=6.5mm,line width=.7pt,font=\small\sffamily}]
\foreach \x/\col/\i/\j/\k/\t in {0/bluegreen/1/2/3/1,4.15/ochre/4/5/6/2,8.30/deep/7/8/9/3}{
\begin{scope}[shift={(\x,0)}]
\draw[draw=\col!65,line width=.7pt] (0,0)--(2.42,0)--(1.21,1.55)--cycle;
\ifnum\t<3 \draw[draw=\col,line width=2.35pt] (0,0)--(2.42,0);\fi
\node[lab,draw=\col,text=\col] at (0,0) {\i};
\node[lab,draw=\col,text=\col] at (2.42,0) {\j};
\node[lab,draw=\col,text=\col] at (1.21,1.55) {\k};
\node[text=\col] at (1.21,-.58) {$B_{\t}$};
\end{scope}}
\end{tikzpicture}
\caption{Three triangle graphs on nine labels. The thick edges give
the witness $\{1,2,4,5\}$. There are $27$ witnesses, no two disjoint,
and four labels are needed to hit them all.}
\label{fig:triangles}
\end{figure}

\subsection{The number of witnesses}

For fixed $n_i,b_i$ one has
\begin{equation}\label{eq:joint}
   e_i\le f(n_i,b_i):=\binom{n_i}{2}-\binom{n_i-b_i}{2}.
\end{equation}
Indeed, the complement of a minimum cover is an independent set of size
$n_i-b_i$. Equality holds exactly when every other pair is an edge,
so the graph is complete multipartite with one part of size $n_i-b_i$
and $b_i$ singleton parts. Consequently the exact maximum of $|\HH|$
for the given parameters is
\[
    \sum_{i<j} f(n_i,b_i)f(n_j,b_j).
\]
Here $s\in\{2,3\}$, $n_i\ge 2$, $1\le b_i<n_i$ and $\sum_i n_i\le n$.
Simultaneous attainability follows from Theorem~\ref{th:construction}
below. The same argument characterizes equality because every $e_i$
is positive.

For the unconstrained count, replace each direction graph by the
complete graph on its vertices for purposes of the upper bound.
With three groups of sizes $x\le y\le z$, merging the two smaller
groups into a clique increases the resulting count by
\[
    xy\binom z2-\binom x2\binom y2>0 .
\]
In fact $2z(z-1)>(x-1)(y-1)$. With two groups, moving one vertex
from the larger to the smaller strictly increases the product of their
edge counts whenever their sizes differ by at least two. This follows,
for $2\le x<y-1$, from
\[
 \frac{\binom{x+1}{2}\binom{y-1}{2}}{\binom{x}{2}\binom{y}{2}}
   =\frac{(x+1)(y-2)}{(x-1)y}>1.
\]
Adding a missing label also increases the product. This proves
\eqref{eq:count}, with equality precisely when all $n$ labels occur
and the two direction graphs are cliques with sizes differing by at
most one. For $n=9$ the graphs $K_4,K_5$ give $6\cdot10=60$ witnesses.

\subsection{The number of deletions}

For two groups, $\tau=\min(b_1,b_2)\le\lfloor m/2\rfloor-1$.
For three, $\sum b_i\le m-3$ implies
$\tau\le\lfloor 2(m-3)/3\rfloor$. This proves \eqref{eq:tau}.
Two or three cliques with sizes as equal as possible attain the
respective bounds. For $n=4,5$ the two-clique construction suffices.

For a bound in terms of $\nu$, take an index $j$ with $p_j$ largest.
The endpoints of a maximum matching form a vertex cover, so
\[
   \tau\le\sum_{i\ne j}b_i\le 2(P-p_j).
\]
If $\nu=P-p_j$, this gives $\tau\le2\nu$. Otherwise $P\le 2\nu+1$
and $p_j\ge\lceil P/3\rceil$, which give
$\tau\le 2\lfloor 2P/3\rfloor\le2\lfloor(4\nu+2)/3\rfloor$.

To attain this last bound for an arbitrary $k\ge1$, split $2k+1$ into
three positive integers $p_1,p_2,p_3$ differing by at most one. Choose
$B_i=K_{2p_i+1}$. The largest $p_i$ is at most $k$, so
Proposition~\ref{prop:formulas} gives
\[
  \nu=k,\qquad
  \tau=2\bigl(2k+1-\lceil(2k+1)/3\rceil\bigr)
      =2\lfloor(4k+2)/3\rfloor.
\]
Figure~\ref{fig:triangles} illustrates $k=1$. It remains to realize
the graphs used in the sharpness arguments.

\section{One-bend arcs on a flat torus}\label{sec:construction}

\begin{theorem}[Realization]\label{th:construction}
Prescribe two or three complete multipartite graphs, each with at least
two nonempty parts, and any number of extra nonroot labels. There is a
rooted arrangement of genus one satisfying \eqref{eq:condition} with exactly these
direction graphs and with the extra labels in no witness. The members
are simple arcs on $\tor=\R^2/\Z^2$, each the projection of a polygonal
arc with at most two straight segments. Each pair crosses transversely
exactly once, all endpoints are free, and there are no triple intersections.
\end{theorem}

\begin{proof}
We use a narrow band around each of two or three closed straight
curves on the torus. Arcs from different bands meet near the origin.
Within one band, two arcs in the same part cross without any lattice
translation. Arcs in different parts meet across one period of the
band. This distinction determines the homology of every pair with
the root.

\smallskip
\noindent\textit{Parameters.}
Number the parts within each graph by $j=0,1,\ldots$, calling them
levels. Let $M$ be the maximum number of levels in a graph and put
\[
  \ee=10^{-3},\qquad \dd=\ee/M,\qquad
  a=\tfrac12-\tfrac1{16M},\qquad I=[-1/2,3/4].
\]
Assign distinct numbers $r\in[0,1/100)$ to the arcs, including the
root and extra labels. For example, use $r=i/(128(n+1))$ for label
$i$. Define
\begin{align*}
 b_r(t)&=\dd r(t+3/16+r),\qquad u_j=(j+1/4)\dd,\\
 f(t)&=8\ee\max\{0,t-a\},\qquad
 H_{j,r}(t)=u_j+b_r(t)+f(t).
\end{align*}
Write $H=H_{j,r}(t)$ for an arc at level $j$ with parameter $r$.
Use the first two or all three of the long types in the table, one
type per graph. Use type $D$ for the root and the extra labels.
The table gives lifts to the plane.
\begin{center}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{cclc}
\hline
Type & Lift & Parameter interval & Period vector\\
\hline
$A$ & $(t,H)$ & $I$ & $(1,0)$\\
$B$ & $(H,t)$ & $I$ & $(0,1)$\\
$C$ & $(t,t+H)$ & $I$ & $(1,1)$\\
$D$ & $(t,-t+b_r(t))$ & $[-1/4,1/4]$ & ---\\
\hline
\end{tabular}
\end{center}
We will use $|b_r(t)|<\dd/100$, $0<H_{j,r}(t)<4\ee$ on $I$, and
\begin{equation}\label{eq:ramp}
      f(1/2)=\dd/2,\qquad f(3/4)=2\ee+\dd/2 .
\end{equation}

\smallskip
\noindent\textit{Crossings within one type.}
For each long type the displayed coordinates are a unimodular linear
image of $(t,H)$. Two points of the same type can coincide modulo
$\Z^2$ only if their parameters are equal or differ by one. Their
heights must then be equal as real numbers.

At a common value of $t$, different levels are disjoint since the gap
in base heights is at least $\dd$. For distinct arcs $r\ne s$ at the
same level, the equation $b_r(t)=b_s(t)$ has the unique solution
\[
           t=-3/16-r-s\ \in\ (-1/4,-1/8).
\]
The crossing is transverse, and no three such arcs pass through the
same point. This also handles all pairs of type $D$.

If the curve parameters differ by one, write them as $t,t-1$ with
$1/2\le t\le3/4$. The height difference between levels $j,k$ is
\begin{equation}\label{eq:height}
    (j-k)\dd+f(t)+b_r(t)-b_s(t-1).
\end{equation}
The derivative of \eqref{eq:height} is $8\ee+\dd(r-s)>0$. By \eqref{eq:ramp}, the difference
is positive throughout for $j\ge k$. For $j<k$ it starts negative and
ends positive, so there is exactly one crossing, as in Figure~\ref{fig:ramp}. In particular an arc
cannot meet itself. The relative translation is precisely the period
vector in the table, with the lower level taken first. No three
same-type arcs meet at a translated crossing, since two of their
parameters would have to agree in $[1/2,3/4]$ or $[-1/2,-1/4]$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\begin{scope}
\draw[->,slate] (0,0) -- (5.75,0) node[right] {$t$};
\draw[->,slate] (.22,-.16) -- (.22,2.72);
\fill[bluegreen!6] (.9,.02) rectangle (5.22,2.67);
\draw[densely dashed,slate!70] (.9,0)--(.9,2.67) (5.22,0)--(5.22,2.67);
\draw[very thick,ochre,densely dashed] (.34,1.61)--(5.5,1.65);
\draw[very thick,bluegreen] (.34,.37)--(.68,.38)--(5.22,2.45);
\fill[deep] (3.427,1.632) circle (2.05pt);
\node[slate,below] at (.9,0) {$1/2$};
\node[slate,below] at (5.22,0) {$3/4$};
\node[ochre,above,font=\small] at (1.72,1.65) {$H_{k,s}(t-1)$};
\node[bluegreen,below,font=\small] at (3.6,1.05) {$H_{j,r}(t)$};
\end{scope}
\begin{scope}[shift={(7.2,0)}]
\draw[->,slate] (0,0) -- (5.75,0) node[right] {$t$};
\draw[->,slate] (.22,-.16) -- (.22,2.72);
\fill[bluegreen!6] (.9,.02) rectangle (5.22,2.67);
\draw[densely dashed,slate!70] (.9,0)--(.9,2.67) (5.22,0)--(5.22,2.67);
\draw[very thick,ochre,densely dashed] (.34,.44)--(5.5,.46);
\draw[very thick,bluegreen] (.34,.54)--(.68,.55)--(5.22,2.62);
\node[slate,below] at (.9,0) {$1/2$};
\node[slate,below] at (5.22,0) {$3/4$};
\node[ochre,above,font=\small] at (4.29,.46) {$H_{j,s}(t-1)$};
\node[bluegreen,above,font=\small] at (1.98,1.57) {$H_{j,r}(t)$};
\end{scope}
\end{tikzpicture}
\caption{Schematic comparison with the translated height (dashed).
Left, $j<k$ gives a crossing in the shaded interval. Right, arcs of
the same level have already crossed before the bend and do not meet
again.}
\label{fig:ramp}
\end{figure}

\smallskip
\noindent\textit{Crossings between types.}
Use coordinates $(x,y)$ modulo one. The four types respectively satisfy
\[
 y=H_A,\qquad x=H_B,\qquad y-x=H_C,\qquad y+x=b_D
 \pmod{1},
\]
where the right sides denote the corresponding function values.
At an intersection of two long types, both coordinates are within
$8\ee$ of an integer. The parameter of each arc is one of its
coordinates. Since the interval $I$ excludes the $8\ee$-neighbourhood
of every nonzero integer, both parameters have absolute value less
than $8\ee$.

For a short arc meeting type $A$ or $B$, its parameter has absolute
value less than $5\ee$ by the same coordinate bounds. For types $C,D$
one has $2t_D=b_D-H_C$ modulo one, with $|2t_D|\le1/2$, hence
$|t_D|<3\ee$. In each case the long parameter also has absolute value
less than $8\ee$. Thus every possible intersection is in the central
coordinate patch, without any translation or bend.

There the lifts are affine lines. Their direction vectors differ in each
coordinate from $(1,0),(0,1),(1,1),(1,-1)$, respectively, by at most
$\dd/100$. Any two different types have determinant of absolute value
greater than $0.99$. The affine intercepts have maximum norm at most
$1.01\ee$. Cramer's rule bounds the absolute values of the two line
parameters by $2(1.01)(2.02)\ee/0.99<5\ee$. Thus the lines meet exactly
once in the required patch, transversely and in the interiors.

A triple involving two arcs of the same type is impossible by the
parameter ranges just found. A triple of distinct types would require
one of
\[
 H_A-H_B-H_C,\quad H_A+H_B-b_D,\quad
 2H_A-H_C-b_D,\quad 2H_B+H_C-b_D
\]
to vanish. On replacing each long height by its base $u_j$ and $b_D$
by zero, each expression has absolute value at least $\dd/4$, by its
fractional part in units of $\dd$. The error is less than $4\dd/100$.
This proves general position and also shows that no crossing is at a
bend or an endpoint.

\smallskip
\noindent\textit{The rooted homology images.}
Subdivide the arcs at their crossings and use the induced rotations.
Compute homology in the displayed torus. Lemma~\ref{lem:surface} does not
require a cellular embedding. The root and any one other arc form a tree.
All crossings with the root occur in the central patch. Starting from
the given root lift and following any arc from its root crossing thus
gives exactly the lift in the table. For any two nonroot arcs, the
class represented by changing from one to the other at their unique
crossing is the difference of the two lifts at that crossing. Indeed,
the winding vector of the closed walk in the torus is its endpoint
displacement in the plane.

These vectors vanish for different types, for equal levels within a
type, and for all pairs involving a short arc. For two different levels
of the same long type, they give its period vector up to sign.
By the walk decomposition in Lemma~\ref{lem:generators}, before using
\eqref{eq:condition}, these classes generate every rooted homology
image since the root and singleton images vanish. There are two
independent period vectors in the full union. Its neighbourhood thus
has genus one. In particular this embedding is cellular.
With at most three nonroot arcs there is at most one direction,
so the restricted intersection form is zero and the arrangement is planar. This verifies
\eqref{eq:condition} and realizes exactly the prescribed graphs.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:extrema}]
Every clique of size at least two is a complete multipartite graph
with singleton parts. Theorem~\ref{th:construction} therefore realizes
each of the equality examples in Section~\ref{sec:count}. It also
realizes the simultaneous equalities in \eqref{eq:joint}.
\end{proof}

\section{Further questions}

For fixed $h$ and $n$, Theorem~\ref{th:structure} reduces maximizing
$|\HH|$ to a finite weighted spanning tree problem. It suffices to
use complete graphs $B_e$, to assign at least two labels to each edge
of $D$, and to use all labels. Indeed every direction belongs to a
basis, so increasing any $w_e$ strictly increases \eqref{eq:enumerate}.
Which one-face graphs and allocations maximize this polynomial when
$h\ge2$?

The lower bound in Theorem~\ref{th:log} uses arcs through a common
point, with shared portions allowed. It would be interesting to
determine the extremal packing--transversal relation for arcs crossing
pairwise exactly once with no triple intersections in higher genus.
Even on the torus, Proposition~\ref{prop:orders} and
Theorem~\ref{th:construction} leave open which comparability graphs
can be realized simultaneously under these crossing restrictions.

\clearpage
\section*{Statement on the use of AI}
This text was generated primarily by OpenAI Codex, which was used to
develop the arguments and constructions, conduct literature searches,
write and run finite checks, draft the text and prepare the diagrams.
The proofs do not depend on the computational checks. At submission,
no part of this work has been checked and understood by a human.

\end{document}